\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=24.75cm,centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Prescribing form-degree isospectrality for Steklov operators},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\title{Prescribing form-degree isospectrality for Steklov operators}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
     \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
     \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par
     \vskip 6pt}
  \endgroup}
\makeatother
\date{}
\begin{document}
\begin{abstract}
For each finite initial window of form degrees, we construct connected orientable flat manifolds with an identical connected totally geodesic boundary whose Raulot--Savo or Karpukhin Steklov spectra agree exactly in a prescribed subset of the window. In a common-cross-section involution model with matching harmonic dimensions, we characterize the simultaneous patterns for the two operators and obtain an analogous prescription for closed orientable flat manifolds.
\end{abstract}
\maketitle

\section{Introduction}

The scalar Steklov problem encodes the geometry of a compact Riemannian manifold through its Dirichlet-to-Neumann map on boundary functions. For differential forms there is more than one natural extension. The Raulot--Savo operator \cite{RS} uses tangential harmonic extension, while Karpukhin \cite{Karp} studies a co-closed harmonic extension and a discrete spectrum on co-closed boundary forms. Both reduce to the classical scalar problem in degree zero. The additional form degrees probe aspects of geometry and topology not captured by functions alone; it is therefore natural to ask which degrees supply independent spectral information.

In their survey Colbois, Girouard, Gordon and Sher \cite[Question 9.18]{survey} ask whether equality of Steklov spectra in one form degree allows inequality in another, separately for the two operators. Proposition 9.16 and Remark 9.17 of their survey transfer Hodge comparisons to ball quotients, which have an orbifold singularity at the center when the action is nontrivial. On closed manifolds, separation of form degrees has a substantial history: Ikeda's lens-space constructions, discussed in \cite[Theorem 2.7]{lauret}, give agreements in initial degree ranges, and Miatello and Rossetti \cite{MR} establish the flat-manifold Hodge trace formula and examples distinguishing selected degrees. Separation of variables on cylinders transfers some closed examples to the Steklov setting, generally with two boundary components.

Here we construct smooth flat fillings with the same single connected boundary and arbitrary finite patterns of exact form-degree agreement, including all multiplicities. The construction also exposes a simultaneous compatibility rule for the two Steklov operators in a shared-cross-section involution model and yields a prescription of Hodge isospectral degrees on closed orientable flat manifolds.

We use spectra with all multiplicities, including zero. For Karpukhin's operator the boundary space consists of co-closed forms. The manifold dimension depends on the prescribed window \(N\).

\begin{theorem}\label{thm:pattern}
Given an integer $N\ge0$ and a subset $S\subset\{0,\ldots,N\}$, for either definition of the Steklov operator on forms there exist smooth compact connected orientable flat manifolds $W_0,W_1$ of dimension greater than $N+1$ with the following properties:
\begin{enumerate}
\item their boundaries are connected, totally geodesic and isometric, with isometric product collars of any prescribed common width;
\item their real cohomology algebras are isomorphic;
\item their spectra in degree $j$ agree if and only if $j\in S$, for $0\le j\le N$.
\end{enumerate}
In particular, for distinct nonnegative integers $p,q$, they can have agreement in degree $p$ and disagreement in degree $q$, for each definition separately.
\end{theorem}

There is also a simultaneous condition in a particular geometric model. To state it, write $r_j,k_j\in\{0,1\}$ for the disagreement indicators in degree $j$ of the two definitions, and set $k_{-1}=0$.
\begin{theorem}\label{thm:joint}
For a model formed from a shared closed cross-section and two free involutions whose invariant harmonic dimensions agree in every degree, the possible indicators in a finite initial window are precisely those satisfying
\begin{equation}\label{eq:condition}
                 r_j+k_j+k_{j-1}\ne1\quad(0\le j\le N).
\end{equation}
Every pattern satisfying \eqref{eq:condition} is realizable with the geometry of Theorem~\ref{thm:pattern}. For distinct \(p,q\) with \(p\ne q+1\), a single pair has \(p\)-agreement and \(q\)-disagreement for both operators simultaneously; for \(p=q+1\) the separate prescriptions are realized by separate pairs.
\end{theorem}

Section~2 derives the exact spectral transfer from involution fillings to signed Hodge eigenspace differences and proves the necessity of \eqref{eq:condition}. Section~3 constructs the free affine torus actions. Section~4 gives the all-frequency trace factorization \eqref{eq:master}. Section~5 realizes the integer coefficient vectors, proving Theorems~\ref{thm:pattern} and~\ref{thm:joint} and the closed-manifold prescription in Corollary~\ref{cor:closed}.

\section{Involution fillings and spectral transfer}

Let $Y$ be a closed connected Riemannian manifold and $\tau_i$ two free isometric involutions. For $L>0$ define
\[
 W_i=([-L,L]\times Y)/\{(t,y)\sim(-t,\tau_i y)\},\qquad
 X_i=Y/\tau_i .
\]
The deck involution on \([-L,L]\times Y\) is free because \(\tau_i\) is free on \(Y\); the quotient \(W_i\) is thus a smooth compact Riemannian manifold with boundary. The upper face $t=L$ parametrizes its entire boundary isometrically by $Y$, and the collar of width less than $L$ is the same product collar on both manifolds. The deformation retraction to $X_i$ follows by equivariant contraction in $t$. If $Y$ is orientable and $\tau_i$ reverses orientation, the quotient $W_i$ is orientable.

Recall the operators \cite{RS,Karp} (Definitions 7.2 and 7.18 in \cite{survey}). For given tangential boundary form $\eta$, the Raulot--Savo operator takes the outward normal contraction of $d\widehat\eta$ where $\widehat\eta$ is a Hodge harmonic extension with vanishing normal component. Karpukhin's definition requires Hodge harmonic and co-closed extension and restricts to co-closed boundary forms. The extension for the latter need not be unique, but the output is: for a difference of two extensions with zero tangential value, integrating the Hodge--Green identity shows that the \(L^2\) norm of the exterior derivative of their difference vanishes.

\begin{proposition}[Exact spectral transfer]\label{prop:transfer}
For either operator, let \(\Delta(\lambda)\) be the signed difference of the dimensions of the invariant boundary eigenspaces, using all forms for Raulot--Savo and co-closed forms for Karpukhin. The signed difference of the Steklov counting measures is \eqref{eq:measure}, with the branches in \eqref{eq:branches}. The two spectra agree if and only if \(\Delta(\lambda)=0\) for every \(\lambda\).
\end{proposition}
\begin{proof}
The Hodge eigenspaces on \(Y\) are invariant under \(\tau_i^*\) and split into its plus and minus eigenspaces. Let $\eta$ be a form with positive or zero Laplacian eigenvalue $\lambda$ and sign $\pm1$. Its extension to the double band is $f(t)\eta$, where
\[
 f''=\lambda f,\qquad f(L)=1,
\]
and parity matches the sign. In the product metric this is Hodge harmonic with no normal component; if $\delta_Y\eta=0$ it is also co-closed. Thus the two branches of spectral values are
\begin{equation}\label{eq:branches}
 s_+(\lambda)=\sqrt\lambda\tanh(L\sqrt\lambda),\qquad
 s_-(\lambda)=\sqrt\lambda\coth(L\sqrt\lambda),
 \quad s_+(0)=0,\quad s_-(0)=1/L.
\end{equation}
Completeness follows by diagonalizing the involution on each of the closed Hodge eigenspaces, whose union spans all boundary forms or the co-closed subspace as appropriate.

Both functions increase strictly (for the second use $\sinh(2x)>2x$), and $s_+(\lambda)<s_-(\lambda)$ at each finite nonnegative $\lambda$. Let $\Delta(\lambda)$ denote the difference, $i=0$ minus $i=1$, of the plus-space dimensions for a given degree and boundary space. The minus difference is its negative since $Y$ is fixed. The Steklov difference of the two counting measures in that degree is
\begin{equation}\label{eq:measure}
 \sum_{\lambda\ge0}\Delta(\lambda)
  \big(\delta_{s_+(\lambda)}-\delta_{s_-(\lambda)}\big).
\end{equation}
If $\Delta$ is not identically zero, the first eigenvalue where it is nonzero gives a noncancelling contribution at $s_+(\lambda)$: no later term contributes there by strict monotonicity and branch order, and previous differences vanish. This proves the spectral equivalence, independently of coincidences between the two branches at later frequencies.
\end{proof}

The plus spaces on \(Y\) correspond to forms on \(X_i\). Write \(D_j(\lambda),E_j(\lambda)\) for the all-form and co-closed differences of the closed quotient multiplicities, respectively.
\begin{lemma}\label{lem:hodge}
For positive \(\lambda\), the signed differences satisfy \eqref{eq:hodge}. If the invariant harmonic dimensions match, the equality holds at zero as well.
\end{lemma}
\begin{proof}
For positive $\lambda$, the identity $\lambda\eta=(d\delta+\delta d)\eta$ gives the orthogonal splitting into exact and co-closed forms. Moreover $d/\sqrt\lambda$ is an isometry from the co-closed eigenspace in degree $j-1$ onto the exact eigenspace in degree $j$, with inverse $\delta/\sqrt\lambda$. It commutes with the involutions. Therefore
\begin{equation}\label{eq:hodge}
 D_j(\lambda)=E_j(\lambda)+E_{j-1}(\lambda),\quad E_{-1}(\lambda)=0.
\end{equation}
At zero, by hypothesis the differences vanish.
\end{proof}
By Proposition~\ref{prop:transfer} the disagreement indicators detect precisely whether \(D_j\) and \(E_j\) are nonzero functions. If exactly one of \(r_j,k_j,k_{j-1}\) equals \(1\), then exactly one of \(D_j,E_j,E_{j-1}\) is nonzero, contradicting \eqref{eq:hodge}. This establishes necessity of \eqref{eq:condition}. We will show sufficiency by constructing $D_j=c_j\mathcal A(\lambda)$, with arbitrary integer coefficients $c_j$ whose first nonzero entry is one, and with a shared nonzero positive-frequency scalar sequence $\mathcal A$.

\section{Free flat actions}

Let $q\ge0$ be an integer, let $6\mid D$, and let $\mathcal L$ be the set of odd prime divisors of $D$, $s=|\mathcal L|\ge1$. Additional rows $(d,b,k)$ have $d\mid D$, $b=0$ or a positive proper divisor of $d$, and $k\ge1$ integral. All coordinate circles used below have circumference one. Define the finite abelian group
\[
 G=((\Z/4\Z)^2)^q\times(\Z/D\Z)\times(\Z/2\Z)^s,\quad
 g=((u_i,v_i)_{i=1}^q,a,(\epsilon_\ell)_{\ell\in\mathcal L}).
\]
All these groups use additive notation. Form a flat torus $\mathcal T$ as the orthogonal product of the following blocks and give $G$ the specified affine action on it.
\begin{enumerate}
\item For each $i$, use eight coordinates. On the first two circles translate by $u_i/4,v_i/4$. On three square plane tori, multiply the complex coordinates by $\mathrm i^{u_i}$, $\mathrm i^{u_i+2v_i}$, and $(-1)^{v_i}$.
\item Include a circle translated by $a/D$. For every $\ell\in\mathcal L$, include two groups of $\ell$ coordinates. On the first group cyclically permute by $a$ steps and add $(a+\epsilon_\ell)/2$ to every coordinate; on the second group add $\epsilon_\ell/2$ to every coordinate without permutation.
\item In a row $(d,b,k)$ use $k$ copies of a permutation space torus. If $b=0$ use $\R^d/\Z^d$. If $b>0$, take
\[
 U_{d,b}=\ker\left(\R^d\longrightarrow\R^b,\ 
    x\longmapsto(\sum_{j\equiv r\bmod b}x_j)_{r=0}^{b-1}\right),
\]
with the induced metric modulo its full lattice $U_{d,b}\cap\Z^d$. Act by cyclic shift by $a$ steps, preserving the displayed kernel, with no translation.
\end{enumerate}
These affine actions commute: the translations are constant on permutation cycles and the rotations are linear isometries. The equations defining the kernels are rational, so their intersections with the integer lattice are full lattices. The first translation circles force $u_i=v_i=0$ for a fixed point, the independent circle forces $a=0$, and the second group for each odd prime forces all $\epsilon_\ell=0$. Thus the entire action is free. The torus dimension is
\begin{equation}\label{eq:dimension}
 8q+1+2\sum_{\ell\in\mathcal L}\ell+\sum_{(d,b,k)}(d-b)k .
\end{equation}

Define subgroups $H_\sigma$ for $\sigma=0,1$ by the mod-two conditions
\begin{equation}\label{eq:subgroup}
 u_i+v_i\equiv a\pmod2\quad\text{for all }i,
 \qquad \sum_i u_i+\sum_\ell\epsilon_\ell\equiv\sigma a\pmod2.
\end{equation}
For each $a$ there are $8^q$ independent choices of the pairs and $2^{s-1}$ choices of the binary variables satisfying the last condition. Hence $|H_\sigma|=D8^q2^{s-1}$. Their $a$-even subgroups coincide in a common subgroup $H$ of index two. Put
$Y=\mathcal T/H$ and $X_\sigma=\mathcal T/H_\sigma$.
The odd coset in each subgroup induces a free isometric involution $\tau_\sigma$ of $Y$. Freeness follows because a fixed point for such an induced map would give an ambient fixed point for some representative in the odd coset.

The linear determinant of the action is $(-1)^{ae}$ where
\[
 e=\sum_{(d,b,k)}k(d-1-\max(0,b-1)).
\]
The plane rotations preserve orientation, odd-length coordinate permutations preserve orientation, and the kernel determinant is the full permutation determinant divided by that on the quotient $\R^b$. Thus $Y$ is orientable and, if $e$ is odd, each induced involution reverses orientation. This makes the band fillings orientable. The connectedness of $Y$ gives connected fillings with connected boundary, and their widths may be chosen arbitrarily.

The map which adds $a\bmod2$ to a single $\epsilon_{\ell_0}$ in \eqref{eq:subgroup} identifies $H_0$ with $H_1$ and preserves their linear actions. Harmonic forms on a flat torus are parallel forms. Harmonic forms on the finite quotients are precisely the invariant parallel forms; their wedge products compute the real cohomology algebra. Thus the real cohomology algebras agree, including their harmonic dimensions. The two involutions even act identically on harmonic forms of $Y$, because their two odd representatives can be matched with identical linear parts.

\section{The all-frequency trace factorization}

For the rest of the paper put $C_j(x)=1-(-x)^j$ for $j\ge1$, $C_0(x)=1$, and define theta functions, for $0<z<1$,
\[
 \Theta_c(z)=\sum_{n\in\Z}e^{2\pi\mathrm i nc}z^{n^2},
 \quad\Theta=\Theta_0,\quad\Theta_*=\Theta_{1/2}.
\]
The Laplace shell parameter is \(\lambda/(4\pi^2)\).
\begin{proposition}[All-frequency trace factorization]\label{prop:trace}
For the closed quotients \(X_0,X_1\) constructed in Section~3,
\begin{equation}\label{eq:master}
 \sum_{j,\lambda}D_j(\lambda)x^j z^{\lambda/(4\pi^2)}
          =B(x)\mathcal A(z),
\end{equation}
where
\begin{align}
 B(x)&=x^q C_1^{3q+1+\sum_{\ell\in\mathcal L}\ell}
          C_3^q\prod_{\ell\in\mathcal L}C_\ell
          \prod_{(d,b,k)}(C_d/C_b)^k,\label{eq:B}\\
 \mathcal A(z)&=\frac{2(-2)^q}{D\,2^s}
 \left(\sum_{a\in(\Z/D\Z)^\times}\Theta_{a/D}(z)\right)
    (\Theta(z)^2\Theta(z^4)\Theta_*(z^4))^q\notag\\
 &\quad\times\prod_{\ell\in\mathcal L}
 (\Theta_*(z^\ell)\Theta(z)^\ell-
       \Theta(z^\ell)\Theta_*(z)^\ell)
       \prod_{(d,0,k)}\Theta(z^d)^k .\label{eq:A}
\end{align}
Although the individual closed spectra may have nonintegral shell indices arising from kernel lattices, their signed difference \eqref{eq:master} has only integer shell indices.
\end{proposition}
\begin{proof}
All the theta and eigenspace series converge absolutely for \(0<z<1\), by the Gaussian decay on a finite-dimensional lattice; the Fourier trace identity is also valid on each finite shell.

On a torus Fourier mode labeled by a dual lattice vector $m$, the pullback by $y\mapsto Sy+t$ takes its frequency to $S^*m$. Only fixed lattice vectors contribute to the trace, with phase $e^{2\pi\mathrm i\langle m,t\rangle}$ and shell weight $z^{|m|^2}$. The generating function of the exterior-power traces is $\det(1+xS^*)$. Thus averaging over a finite subgroup projects to invariant eigenspaces, proving the trace formula used here (compare \cite[Theorem 3.1]{MR}). In particular the formula includes pure translations.

The difference of the subgroup projections for $H_0,H_1$, as a weighted average over all $G$, is given by the weight
\begin{equation}\label{eq:weight}
 (1-(-1)^a)(-1)^{\sum_\ell\epsilon_\ell}
     \prod_{i=1}^q((-1)^{u_i}-(-1)^{v_i}).
\end{equation}
Indeed this vanishes unless $a$ and every $u_i+v_i$ are odd. Then its absolute value is $2^{q+1}$, the ratio $|G|/|H_\sigma|$, and its sign singles out which last constraint in \eqref{eq:subgroup} holds: $(-1)^{\sum u_i+\sum\epsilon_\ell}=(-1)^\sigma$.

\emph{Eight-dimensional blocks.}
Dropping the index \(i\), when \(u\) is odd and \(v\) even the first two plane rotations act by \(\mathrm i^u\) and \(\mathrm i^{u+2v}=\mathrm i^u\), neither of which fixes a nonzero vector, while the third is the identity. When \(u\) is even and \(v\) odd, the first two are \(I\) and \(-I\) in some order, since \(\mathrm i^{u+2v}=-\mathrm i^u\), while the third is \(-I\). The invariant lattice contributions in both cases after swapping $u,v$ are
$\Theta_{u/4}\Theta_{v/4}\Theta^2$. The difference of exterior traces (odd-even minus even-odd) is
\[
 (1+x)^4((1+x^2)^2-(1-x)^4)=4x C_1^3 C_3.
\]
The weight for odd-even is $-2$. Averaging the quarter-circle theta functions over their odd and even classes leaves respectively $\Theta_*(z^4)$ and $\Theta(z^4)$; after the factor $1/16$ and four choices one obtains
$-2x C_1^3 C_3\Theta^2\Theta(z^4)\Theta_*(z^4)$ for each block.

\emph{Odd-prime blocks.} If \(a\) is odd and some \(\ell\mid a\), the $\ell$-cycle block has trivial permutations. The two binary choices exchange which of the two coordinate groups is translated by a half-turn, and their contributions cancel under the sign in \eqref{eq:weight}. All other blocks are independent of that binary variable. The $a$-even terms vanish as well. It follows that only units $a\bmod D$ survive. For a unit, the first group of $\ell$ coordinates is one cycle, with fixed dual lattice generated by the all-one vector of squared norm $\ell$. Translation yields the signed theta function there for binary value zero, and the unsigned one for value one. The second group has \(\ell\) standard coordinate axes. The signed difference yields the \(\ell\)-factor in \eqref{eq:A}, with exterior trace \(C_\ell C_1^\ell\).

\emph{Circle and permutation blocks.} The independent translated circle yields \(C_1\Theta_{a/D}\). In a permutation row with $d\mid D$, a unit acts as one $d$-cycle, whose exterior trace is $C_d$, and whose fixed frequency lattice has square lengths $dn^2$ when $b=0$. For $b>0$ the quotient is the $b$-cycle representation, so the exterior trace on the kernel is $C_d/C_b$. The kernel has no nonzero fixed dual vector, as the single fixed line of the original representation maps nontrivially to the quotient. Thus the kernel contributes only the constant factor \(1\) to the frequency series. Multiplication, the factor two for odd \(a\), and the remaining normalized average \(1/(D2^s)\) give \eqref{eq:master}--\eqref{eq:A}.
\end{proof}

Every odd-prime factor of \eqref{eq:A} begins at $4\ell z$ because the line-theta contribution at weight $\ell\ge3$ has constant one, and $\Theta(z)^\ell-\Theta_*(z)^\ell$ has first coefficient $4\ell$. The remaining theta factors have constant term \(1\), and the unit sum has constant term \(\varphi(D)\). Substituting \(\varphi(D)/D=\tfrac12\prod_{\ell\in\mathcal L}(\ell-1)/\ell\), since \(2\mid D\), into \eqref{eq:A}, and using \(s=|\mathcal L|\), gives
\begin{equation}\label{eq:first}
 [z^n]\mathcal A=0\quad (n<s),\qquad
 [z^s]\mathcal A=(-2)^q\prod_{\ell\in\mathcal L}2(\ell-1)\ne0 .
\end{equation}
The first nonzero coefficient of \(B\) in \eqref{eq:B} is \([x^q]B=1\). By \eqref{eq:hodge}, the co-closed positive-frequency weights are the coefficients of $B/(1+x)$, while the all-form weights are those of $B$. The zero-frequency differences vanish by the harmonic argument. The full Steklov spectral differences are therefore given by \eqref{eq:measure}. Whenever the degree-\(j\) coefficient of \(B\) (for Raulot--Savo) or \(B/(1+x)\) (for Karpukhin) is nonzero, the lowest disagreeing eigenvalue is \(2\pi\sqrt s\tanh(2\pi L\sqrt s)\), where \(s=|\mathcal L|\). Its multiplicity difference equals that coefficient times \([z^s]\mathcal A\) in \eqref{eq:first}.

\section{Realization of arbitrary finite weights}

Let integers $c_0,\ldots,c_N$ have first nonzero entry $c_q=1$. Put $m=N-q$, $F(x)=\sum_{j=0}^m c_{q+j}x^j$, so $F(0)=1$. There are unique integers $v_1,\ldots,v_m$ such that
\[
 F\equiv\prod_{j=1}^m C_j^{v_j}\pmod{x^{m+1}} .
\]
Inductively divide the matched previous factors out of $F$, and multiply the coefficient of $x^j$ by $(-1)^{j+1}$ to obtain $v_j$. A negative power has an integral formal expansion since $C_j(0)=1$. This proves existence and uniqueness by matching one coefficient at a time.

Let $L_0$ be the smallest even power of two strictly greater than $m$, and use
$D=L_0\operatorname{lcm}(6,\{j:v_j\ne0\})$. Start with the base action and then subtract from the $v_j$ the base exponents of
\[
 C_1^{3q+1+\sum_{\ell\in\mathcal L}\ell}C_3^q
     \prod_{\ell\in\mathcal L}C_\ell.
\]
Call the resulting exponents $w_j$ for $j\le m$. Every \(j\) with \(w_j\ne0\) divides \(D/L_0\): it either occurs among the original \(v_j\ne0\) indices or is one of \(1,3\) or an odd prime divisor of \(D\). The odd prime divisors of \(D\) and \(D/L_0\) coincide since \(L_0\) is a power of two, and \(6\mid D/L_0\). For $w_j>0$, add row $(j,0,w_j)$. For \(w_j<0\), choose the smallest power of two \(2^\alpha\) with \(d=j2^\alpha>m\) and add row \((d,j,-w_j)\). Since \(j\ge1\) and \(L_0>m\) is a power of two, \(2^\alpha\le L_0\), hence \(2^\alpha\mid L_0\). Together with \(j\mid(D/L_0)\) this proves \(d\mid D\). Also \(\alpha\ge1\), since \(j\le m\), so \(j<d\). The genuine orthogonal kernel representation \(U_{d,j}\) has dimension \(d-j>0\) and exterior polynomial \(C_d/C_j\equiv C_j^{-1}\pmod{x^{m+1}}\). It realizes the required negative exponent. Finally add two or three $L_0$-cycles, choosing the parity so that $e$ is odd. They preserve the requested coefficients, flip the parity of \(e\) per cycle, and ensure $\dim Y\ge8q+2L_0>N$; for $q=0$ this dimension plus the independently translated circle is greater than $N+1$. Thus the filling dimensions are strictly greater than $N+1$ in all cases. The resulting polynomial satisfies
$B\equiv\sum_{j=0}^N c_jx^j\pmod{x^{N+1}}$,
and \eqref{eq:first} prevents cancellation of the common scalar sequence. For a zero pattern take identical geometric objects, for instance the band with involution of an $(N+2)$-torus translating the first coordinate by a half-turn and reversing the second.

\noindent\emph{Separate prescriptions.} For Raulot--Savo choose $c_j=1$ on disagreement positions and zero on agreement positions. For Karpukhin choose $h_j=1$ on disagreement positions and zero elsewhere, put $h_{-1}=0$ and $c_j=h_j+h_{j-1}$. In each case the first nonzero $c$ is one. This proves Theorem~\ref{thm:pattern}.

\newpage
\noindent\emph{Simultaneous patterns.} Proceed inductively. Set $h_{-1}=0$. If $k_j=0$ set $h_j=0$. If $k_j=1$ and $h_{j-1}=0$ set $h_j=1$. If $h_{j-1}\ne0$ and $k_j=1$, set $h_j=-h_{j-1}$ when $r_j=0$ and $h_j=h_{j-1}$ otherwise. Condition \eqref{eq:condition} ensures in every case that $c_j=h_j+h_{j-1}$ is nonzero exactly when $r_j=1$, and its first nonzero entry is one. Applying the construction gives $D_j=c_j\mathcal A$ and $E_j=h_j\mathcal A$ by \eqref{eq:hodge}. Necessity has already been proved. To separate degrees $p\ne q$ for each operator, one may choose respectively $B\equiv x^q$ and $B\equiv x^q(1+x)$ in the finite window. For \(p\ne q+1\), the second choice works simultaneously for both operators. When \(p=q+1\), the desired indicators would satisfy \((r_p,k_p,k_{p-1})=(0,0,1)\), contrary to \eqref{eq:condition}, so two separate pairs give the requested separations in the involution model. Theorems~\ref{thm:pattern} and \ref{thm:joint} follow.

As a concrete example, the Raulot--Savo pattern of disagreement only at degree two within degrees zero through five uses $q=2$, $D=24$, $\mathcal L=\{3\}$ and rows $(4,1,10),(6,3,3),(4,0,2)$. Equation \eqref{eq:dimension} gives a \(70\)-dimensional boundary and \eqref{eq:first} gives first scalar difference \(16\).

\begin{corollary}\label{cor:closed}
For any finite initial window, connected closed orientable flat manifolds with the same real cohomology algebra realize arbitrary prescribed Hodge isospectral degrees in that window.
\end{corollary}
\begin{proof}
In the preceding construction choose two or three final $L_0$-cycles so that $e$ is even instead of odd. Use the closed spaces $X_0,X_1$ themselves. They are now orientable, the action remains free, and the trace argument and harmonic invariants are unchanged. The final \(L_0\)-cycles have length exceeding \(m=N-q\), so their exterior polynomials are \(1\) modulo \(x^{m+1}\) and they preserve the prescribed window \(0\le j\le N\). For the all-zero difference pattern choose identical flat tori.
\end{proof}

\section*{Declaration of AI assistance}
OpenAI's ChatGPT and Codex were used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}